\documentclass[11pt,letterpaper]{article}
\usepackage[margin=0.88in]{geometry}
\usepackage{amsmath,amssymb}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[colorlinks=true,linkcolor=blue,urlcolor=blue,citecolor=blue]{hyperref}
\usepackage{microtype}
\newcommand{\src}[1]{\href{https://github.com/gpartin/LeanLaplaceMaximumPrinciple/blob/b7e1b167c2bc8a02d77a2ea032817710d4886324/LeanLaplaceMaximumPrinciple/#1.lean}{\texttt{#1.lean}}}
\title{A native Laplace maximum principle and finite Dirichlet response from a reciprocal two-field action}
\author{Greg D. Partin\\Emergent Physics Lab}
\date{Version 1.1, January 2027}
\hypersetup{pdftitle={A native Laplace maximum principle and finite Dirichlet response from a reciprocal two-field action},pdfauthor={Greg D. Partin},pdfsubject={Lean 4 formalization of conditional mathematical claims},pdfkeywords={Laplace equation, maximum principle, Dirichlet problem, harmonic measure, discrete lattice, Lean 4}}
\begin{document}
\maketitle
\begin{abstract}
We derive the stationary real regulator tangent from a prepared matter-free sector of a fixed reciprocal two-field lattice action. An exact fifth-order factorization of the native force isolates its linear spring response at a uniform reference state. The resulting spatial equation is a positive weighted mean-value law. For finite nonempty site sets in which every site reaches a prescribed boundary along native neighbor paths, we formalize the maximum and comparison principles, existence and uniqueness of the Dirichlet solution for arbitrary real source and boundary values, and stability under boundary perturbations. The finite harmonic boundary basis has nonnegative coefficients summing to one; reachability is essential, as a disconnected control demonstrates. With supplied spatial Taylor data, the harmonic extension satisfies a pointwise continuum residual bound $2M\epsilon^2$. These are Lean 4 checked consequences of the prescribed stationary linear tangent, not a physical gravitational potential, a nonlinear occupied-universe maximum principle, or empirical validation.
\end{abstract}
\section{Fixed action, spatial operator, and prepared tangent}
The canonical V3.7 reciprocal action and C19 cubic geometry are imported unchanged from the pinned C19Core source \cite{core}. The two fields are $\Psi$ and $\chi$; the present proof selects real collinear amplitudes with no matter field and a uniform regulator reference $\chi=19$. This is a mathematical reference used to compute a first variation, not a claim that physical matter-free space attains this value. Six face neighbors have weight 2 and twelve edge neighbors have weight 1; the center is the nineteenth stencil site. Thus the native directional weights $w_n>0$ sum to 24. For real profile $u$ define the exact spring
\begin{equation}
 (Su)_i=2\sum_n w_n(u_{i+n}-u_i).
 \label{eq:spring}
\end{equation}
The factor 2, weights, and reversible neighbor map are inherited from the canonical action's collinear sector. Let $q_t$ be the prepared layer with amplitudes $(0,19+t u_i)$ at each site. The actual full centered update on this layer and arbitrary preceding collinear amplitudes, for any step $h$, is the collinear step of the imported action (\src{ActionTangent}, \texttt{chiProbe\_\allowbreak{}full\_\allowbreak{}native\_\allowbreak{}step}). The proof then takes the tangent of the regulator force; it does not assume a discrete Laplace equation as an input. All coefficients in this article are native, not calibrated physical units.
\newpage
\section{Exact native response and weighted mean-value law}
For the prepared amplitude $t$, the exact regulator-force component on $q_t$ at site $i$ is
\begin{align}
 F_\chi(q_t)_i&=t(Su)_i-t^5 \mathcal R(u_i,t),\label{eq:force}\\
 \mathcal R(x,t)&=\frac{3(38x+tx^2)^5(19+tx)}{19^8}.
\end{align}
This is \texttt{probe\_\allowbreak{}force\_\allowbreak{}exact} in \src{ActionTangent}. It follows by specializing the imported collinear native force; the sixth-power regulator well yields the fifth-order force factor. The exact full update bridge preceding this identity preserves the original reciprocal action. There is no new spatial or gravitational law inserted. At $t=0$ the force is zero. For $t\ne0$ the normalized response is $(Su)_i-t^4\mathcal R(u_i,t)$. The second term tends to zero as $t\to0$ for fixed profile and site by continuity of its polynomial factor. Extending the quotient by $(Su)_i$ at zero, the theorem \texttt{probe\_\allowbreak{}response\_\allowbreak{}tends\_\allowbreak{}spring} proves that its limit is $(Su)_i$.

The stationary linear tangent therefore has $Su=0$ at interior sites. The stationarity definition and action-derived neighbor sum are formalized in \src{Stationary}. Since the actual directed weight total is 24, equation (\ref{eq:spring}) yields the exact equivalence
\begin{equation}
 \boxed{(Su)_i=0\quad\Longleftrightarrow\quad
       u_i=\frac1{24}\sum_n w_n u_{i+n}.}
 \label{eq:mean}
\end{equation}
This is a local mean-value law with strictly positive \emph{directional} weights. It is distinct from the finite boundary response weights derived later, which are only nonnegative. Constants are harmonic and subtraction preserves harmonicity.
\section{Local extremum propagation and finite maximum principle}
Suppose $u_i$ is a global maximum of a real profile $u$ and $Su=0$ at $i$. Each summand $w_n(u_i-u_{i+n})$ is nonnegative. The mean-value law makes their sum zero, and strict positivity of every $w_n$ forces $u_{i+n}=u_i$ for every direction. This is the exact local statement \texttt{harmonic\_\allowbreak{}max\_\allowbreak{}propagates} in \src{Maximum}. Negation gives the corresponding minimum fact. If every site is harmonic and all sites can be reached from one attaining global maximum along native paths, the same propagation proves the strong principle that the profile is constant (\src{Boundary}). No assumption of an interior maximum for an arbitrary infinite domain is made.

For the boundary theorem let $X$ be a finite nonempty site set and $B\subseteq X$ a specified boundary. Assume every site has a finite path along the native neighbors leading to some site of $B$; this is the formal \texttt{BoundaryReachable} predicate. For a harmonic interior, $Su_i=0$ for $i\notin B$, a global maximum exists by finite maximum attainment. If its attaining site is interior, propagation along a path to the boundary shows that some boundary site also attains the maximum. The analogous argument gives the minimum. In particular, if $m\le u_b\le M_0$ for every $b\in B$, then
\begin{equation}
                   m\le u_i\le M_0\quad\text{for all }i\in X.
 \label{eq:max}
\end{equation}
This is the weak maximum and minimum principle under the stated finite and reachability assumptions. The bound includes the boundary by construction.
\newpage
\section{Comparison, source signs, and the Dirichlet problem}
Let $u,v$ be real profiles harmonic away from $B$, with $u_b\le v_b$ on $B$. Then $u-v$ is harmonic away from $B$, is nonpositive on $B$, and the weak maximum principle gives $u_i\le v_i$ everywhere. Equal boundary values therefore force equality. If the absolute boundary difference is bounded by $\delta$, application to the difference and its negative gives the exact stability estimate
\begin{equation}
       |u_b-v_b|\le\delta\ (b\in B)\quad\Longrightarrow\quad
       |u_i-v_i|\le\delta\ (i\in X).
 \label{eq:stable}
\end{equation}
The comparison, uniqueness and stability statements are in \src{Boundary}. The sign convention of the native spring matters for inhomogeneous problems: at a global maximum, $Su\le0$. If $Su\ge0$ in the interior, the same maximum propagation applies. Hence $Sv\le Su$ in the interior and $u_b\le v_b$ on $B$ imply $u_i\le v_i$ everywhere (\texttt{poisson\_\allowbreak{}comparison}, \src{Subharmonic}). A positive source and zero boundary for this sign convention imply a nonpositive stationary response; at an interior site with strictly positive source the response there is strictly negative (\src{SourceResponse}). These statements concern real mathematical forcing data, not a measured matter source or physical gravitational potential.

Existence for arbitrary real interior source $f$ and prescribed boundary values $a$ is not inferred from uniqueness alone. On the finite-dimensional real profile space $\mathbb R^X$, the native grounded linear operator is defined by
\begin{equation}
 (A_Bu)_i=\begin{cases}
 u_i,& i\in B,\\ (Su)_i,& i\notin B.
 \end{cases}
\end{equation}
Its kernel is zero: if two profiles have the same image, their difference has zero spring in the interior and zero boundary values, so (\ref{eq:max}) forces it to vanish. Therefore $A_B$ is injective. The imported Mathlib finite-dimensional linear endomorphism theorem \texttt{LinearMap.injective\_\allowbreak{}iff\_\allowbreak{}surjective} makes $A_B$ surjective, producing a linear equivalence with the same profile space. The formal endpoint \texttt{dirichlet\_\allowbreak{}existsUnique} in \src{DirichletExistence} asserts
\begin{equation}
 \boxed{\exists! u:\ X\to\mathbb R,\quad
 \begin{cases}(Su)_i=f_i,&i\notin B,\\u_b=a_b,&b\in B.\end{cases}}
 \label{eq:dirichlet}
\end{equation}
Every finite reachable problem with real data thus has a unique response; comparison also bounds solutions with the same interior source by the boundary difference. Homogeneous harmonic extension is obtained with $f=0$.

\textbf{Necessary scope control.} In the formal two-site disconnected geometry, each neighbor step stays at its starting site. Mark one of the sites as the boundary. The zero profile and the profile taking value zero at the boundary site and one at the other have exactly zero spring and agree at the boundary, but are different. This is \texttt{dirichlet\_\allowbreak{}uniqueness\_\allowbreak{}needs\_\allowbreak{}reachability} in \src{DisconnectedControl}. The same module proves a boundary in only one copy of a disconnected periodic geometry cannot be reached from the other copy. These controls explain why the reachability hypothesis is essential; they are not physical or numerical experiments.
\newpage
\section{Finite harmonic boundary representation}
For each $b\in B$, let $W_b$ be the unique harmonic extension of the boundary value one at $b$ and zero at every other boundary site. This is \texttt{boundaryWeight} in \src{HarmonicMeasure}. Comparison with constant zero and constant one proves $0\le W_b(i)\le1$. Summing the basis functions gives a harmonic profile that equals one everywhere on $B$; uniqueness makes it the constant one profile. The precise formal partition theorem is
\begin{equation}
 \boxed{W_b(i)\ge0\ (b\in B),\qquad\sum_{b\in B}W_b(i)=1}
 \label{eq:partition}
\end{equation}
for every site. These are \emph{nonnegative}, not strictly positive coefficients. A weight can vanish, for example at a distinct boundary site. No claim is made that each boundary point influences all interior sites in arbitrary reachable geometry.

For arbitrary real boundary values $a$, the linear combination $\sum_{b\in B}a_b W_b(i)$ is harmonic on the interior and has the prescribed boundary values. Uniqueness yields the exact representation theorem \texttt{harmonic\_\allowbreak{}boundary\_\allowbreak{}representation} in \src{BoundaryRepresentation}:
\begin{equation}
                   u_i=\sum_{b\in B}a_b W_b(i).
 \label{eq:repr}
\end{equation}
Consequently the harmonic extension is a convex combination of boundary data at each site, giving a concrete finite version of the maximum principle. Here ``harmonic measure'' denotes the finite set of nonnegative boundary basis weights, not a continuum boundary measure or a physical probability model.
\section{Conditional continuum residual}
Let $\epsilon>0$ denote lattice spacing, $H_i$ a supplied spatial Hessian and $M$ the constant in the imported fourth-order spatial Taylor control $\texttt{SpatialTaylor}$. The exact normalized operator is $S_\epsilon u=Su/(12\epsilon^2)$. Core's existing weighted second-moment spatial estimate supplies
\begin{equation}
 |(Su)_i-12\epsilon^2\operatorname{tr}H_i|\le24M\epsilon^4.
\end{equation}
Divide by $12\epsilon^2>0$. The theorem \texttt{normalizedSpring\_\allowbreak{}consistency} (\src{ContinuumControl}) gives:
\begin{equation}
       |(S_\epsilon u)_i-\operatorname{tr}H_i|\le2M\epsilon^2.
\end{equation}
For the unique zero-source finite extension with these Taylor data and a specified interior site, the exact spring there vanishes. Thus the formal endpoint \texttt{finite\_\allowbreak{}extension\_\allowbreak{}continuum\_\allowbreak{}residual} is
\begin{equation}
                     \boxed{|\operatorname{tr}H_i|\le2M\epsilon^2.}
 \label{eq:residual}
\end{equation}
With appropriate continuum Hessian interpretation this is a pointwise consistency certificate toward $\Delta u=0$. It is conditional on the supplied Taylor hypotheses for the finite extension. It is not a construction of smooth interpolants, convergence of discrete solutions or convergence of a nonlinear model; no continuum boundary regularity, physical gravity or empirical field law is implied.
\newpage
\section{Verification, meaning, and remaining work}
The mathematical novelty claimed is the explicit bridge from the unchanged reciprocal action, through a prepared real matter-free response and its native weights, to a finite stationary boundary problem. Classical finite maximum, comparison and Dirichlet principles are established mathematics; this work does not claim their discovery. Related prior Helmholtz, finite Green, and gravitational clock-response research concerns different hypotheses and targets. This stationary tangent proof is not evidence of a physical gravitational potential or an equation for arbitrary occupied nonlinear fields. In particular, the nonlinear remainder in (\ref{eq:force}) does not vanish at arbitrary nonzero amplitude. Further work would need controlled refinement of actual finite solutions with suitable continuum regularity, physical calibration, and separate nonlinear response analysis before asserting broader claims.

The exact owner source pin for this preprint is \href{https://github.com/gpartin/LeanLaplaceMaximumPrinciple/tree/b7e1b167c2bc8a02d77a2ea032817710d4886324}{\texttt{b7e1b167}}. The action provider is C19Core \href{https://github.com/gpartin/C19Core/tree/8a93eee2bf11813d8aabc2bec2dac035f96df7a2}{\texttt{8a93eee2}} and the pinned Lean 4.37.0 lock resolves Mathlib \href{https://github.com/leanprover-community/mathlib4/tree/b19a33db3379b26e9dd8e640ee93c4f0548fca0a}{\texttt{b19a33db}}. The direct owner main \href{https://github.com/gpartin/LeanLaplaceMaximumPrinciple/actions/runs/53475050787}{verification run 53475050787} completed successfully with 7,725 build jobs, the public theorem audit and exact dependency preservation. All 22 explicit axiom reports list only \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. The project uses the existing Core action, stencil and Taylor estimate and Mathlib finite maximum attainment and linear endomorphism surjectivity; the native action-to-boundary bridge is checked in this consumer. No local private discovery limitation is represented as a successfully completed search. The owner's proof scope documents that unrelated private directories blocked one discovery preflight, distinct from the successful owner build and audit.

The pinned public source and \href{https://github.com/gpartin/LeanLaplaceMaximumPrinciple/blob/b7e1b167c2bc8a02d77a2ea032817710d4886324/Audit.lean}{\texttt{Audit.lean}} allow independent inspection and verification in a fresh environment:
\begin{verbatim}
git clone https://github.com/gpartin/LeanLaplaceMaximumPrinciple
cd LeanLaplaceMaximumPrinciple
git checkout b7e1b167c2bc8a02d77a2ea032817710d4886324
lake build LeanLaplaceMaximumPrinciple
lake env lean Audit.lean
\end{verbatim}
The source hyperlinks identify exact theorem statements and assumptions. No independent upstream acceptance or journal peer review is asserted here; later acceptance, if any, should be recorded separately from the immutable owner proof.

\textbf{AI assistance.} The author directed the research. ChatGPT and Codex assisted research, Lean proof development, verification and manuscript preparation. Formal kernel verification is distinct from the validation of modeling assumptions or empirical claims.

\textbf{License.} Manuscript: Creative Commons Attribution--NonCommercial--NoDerivatives 4.0 International (CC BY-NC-ND 4.0). The original pinned owner Lean source is MIT licensed; this manuscript license is separate.
\paragraph{LeanPool acknowledgment and contributor provenance.} The author thanks the LeanPool maintainers and reviewers for formal-source review, integration and reproducibility checks. Formal verification concerns the mathematical statements under their stated hypotheses; it does not constitute journal peer review, experimental validation or endorsement of the physical model. This edition records the accepted stationary-tangent maximum principle and finite Dirichlet-response port without changing any theorem or physical claim. The current accepted proof is \href{https://github.com/LeanPool/lean-pool/pull/1874}{LeanPool PR 1874}, merged 2027-01-03 (UTC), \href{https://github.com/LeanPool/lean-pool/commit/f71ca93708ae1603a169b6787e1eaf92608a19f9}{immutable merge f71ca937}. This acknowledgment-only edition changes neither the mathematical statements nor the source pins of the earlier manuscript.

\end{document}